\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,left=26mm,right=26mm,top=26mm,bottom=26mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{microtype,fancyhdr,tikz}
\definecolor{ink}{HTML}{18334D}
\definecolor{sea}{HTML}{006B86}
\definecolor{rust}{HTML}{A74410}
\definecolor{guides}{HTML}{C3CED6}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
  pdftitle={Bias Thresholds and the Cost of Spectral Certification Near a Geometric Transition},
  pdfsubject={Minimax testing of spectral mass under history-dependent measurement bias},
  pdfauthor={Atsuo Sadahiro}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\KL}{\operatorname{KL}}
\newcommand{\kl}{\operatorname{kl}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\HH}{\mathcal H}
\newcommand{\loss}{\mathcal I_\beta}
\newcommand{\norm}[1]{\lVert #1\rVert_{\mathrm A}}
\newcommand{\Si}{\operatorname{Si}}

\newcommand{\bb}{\bar\beta}
\newcommand{\eps}{\varepsilon}
\newcommand{\dlt}{\Delta}

\selectfont
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink}Bias Thresholds and the Cost of Spectral\\[4pt]
Certification Near a Geometric Transition\par}
\vspace{4mm}
{\large Atsuo Sadahiro\par}
{\small Independent Researcher \enspace$\cdot$\enspace
ORCID \href{https://orcid.org/0009-0007-0245-0426}{0009-0007-0245-0426}\par}
\end{center}
\begin{abstract}
We test whether a spectral law is concentrated below a gap or supported above it. Each binary Fourier observation at time $t$ costs $\max(1,t)^\alpha$, with $2<\alpha\leq 6$. Its conditional mean may deviate from its nominal value by up to $\beta$, depending on the action and the history. Near a geometric transition we determine the minimax cost up to constant factors for both pathwise and worst-case expected budgets. Two bias thresholds govern the cost increase. Between them, only the initially cheaper geometry incurs an increasing penalty. Reducing the error target $e$ contributes a factor of $\log(1/e)$ for either budget. The lower bound controls relative entropy at resonant times by spreading a common spectral component over an interval. A localized Fourier statistic attains the orders. We characterize identifiability, bound discretization errors and give a finite example in which a two-stage test costs less than any test restricted to one deterministic time.
\end{abstract}
\section{The question and the experiment}\label{intro}
A small gap in the support of a spectral law can be expensive to resolve. A systematic error in each measured mean introduces a second scale. Repeating a measurement controls its random fluctuation, but its mean can stay on the same side of the nominal value on every repetition. We ask how much accuracy is needed to preserve the cost of a test with ideal means, and how that cost rises as the accuracy deteriorates.

Fix $1/4\le r\le1/3$, $0<\delta<r$ and $0<\tau<1/2$. The unknown probability measure $\mu$ on $[-1,1]$ belongs to one of two classes,
\begin{equation}\label{classes}
 \A=\{\mu:\mu(|x|\le r-\delta)\ge1-\tau\},\qquad
 \B=\{\mu:\mu(|x|\ge r)=1\}.
\end{equation}
The observer selects $v=(t,\phi)$, $t\ge0$, $\phi$ modulo $2\pi$, and receives a sign $Y$. For each past history $\mathcal F$ and current action we require
\begin{equation}\label{model}
 \left|\E[Y\mid\mathcal F,v]-m_\mu(v)\right|\le\beta,\qquad
 m_\mu(v)=\int\cos(tx+\phi)\dd\mu(x),\qquad P(t)=\max(1,t)^\alpha .
\end{equation}
Here $P(t)$ is the charge for that observation. The law $\mu$ stays fixed. The response kernel is causal. It may depend on the law, the action and the observed past. It has no access to future private random draws. In particular, two candidate laws can have different biases. Time and phase are calibrated. Only the sum of observation prices is charged.

Fix $0<e<1/2$. Let $B_e(\beta)$ be the infimum of pathwise budgets giving both errors at most $e$, uniformly over the laws and allowed kernels. The observer may randomize, adapt and stop, with an eventual decision required. The budget must hold for every seed and every path. Write $E_e(\beta)$ for the analogous infimum of the worst expected price. Infeasible infima are infinite.
\newpage
\section{Budget laws and the two bias scales}\label{laws}
Use the following parameters and asymptotic regime,
\begin{equation}\label{regime}
\begin{gathered}
 2<\alpha\le6,\quad R=\tau/\delta\longrightarrow\infty,\quad
 \tau R^{\alpha-1}\le M,\quad s=1-3r,\quad c=sR,\quad
 |c-1/2|\le\rho=2^{-25},\\
 p=\alpha-2,\qquad q=p/\alpha,\qquad a=q/(1+q),\qquad
 h_0=R^{-q},\qquad h=\max(h_0,|c-1/2|).
\end{gathered}
\end{equation}
Fix $\alpha,M$ as above with $M>0$, and $0<e_0<1/2$. Comparisons are uniform for large $R$ and $0<e\le e_0$. The symbols $\lesssim$ and $\asymp$ allow constant factors depending on those fixed parameters. The radius $\rho$ is a conservative choice. Define
\begin{equation}\label{params}
 k=\frac\beta\delta,\quad z=\frac\beta\tau,\quad
 H=\max(h,z^a),\quad T=\max(1,k/H),\qquad
 \bb=\frac{2^{-14}}{1+\log_2(1/\delta)} .
\end{equation}

\begin{theorem}[Uniform budget and risk dependence]\label{main}
For $0\le\beta\le\bb$ under \eqref{regime},
\begin{equation}\label{order}
 \boxed{\displaystyle\quad
 \frac{\delta^2 B_e(\beta)}{\log(1/e)}\asymp
 \begin{cases}
 H^{-2}T^p & \beta\le\tau,\quad c\le1/2,\\
 (RH)^p & \beta\le\tau,\quad c\ge1/2,\\
 k^p & \tau\le\beta\le\bb .
 \end{cases}\quad}
\end{equation}
The expressions agree on their common boundaries. They also hold for $E_e(\beta)$. A deterministic nonadaptive list with maximum time $O(R)$ suffices for $\beta\le\tau$. Above $\tau$ a randomized nonadaptive list with maximum time $O(k)$ and a deterministic price bound suffices.
\end{theorem}

At zero bias and fixed risk we recover the law of \cite[Theorem~1]{p3}. For the comparison below, choose $c_\pm=1/2\pm\dlt$, $0\le\dlt\le\rho$, and $r_\pm=(1-c_\pm/R)/3$, keeping all other parameters equal. Compare the budgets $B_\pm$ at the same risk $e$. The signs refer to $c$. Both geometries have $h=\max(\dlt,h_0)$. Set
\begin{equation}\label{scales}
 b_-=\delta h,\qquad b_+=\tau h^{1/a},\qquad
 \frac{b_+}{b_-}=\left(\frac{h}{h_0}\right)^{1/q}\ge1 .
\end{equation}

\begin{corollary}[Preservation of the ideal order]\label{preserve}
Along such sequences at a common risk, for either choice of sign and arbitrary $\beta\ge0$,
\begin{equation}\label{retention}
 B_\pm(\beta)=O(B_\pm(0))\quad\Longleftrightarrow\quad \beta=O(b_\pm).
\end{equation}
For $0\le\beta\le\bb$ the relative cost of the two geometries satisfies
\begin{equation}\label{ratio}
 \frac{B_+(\beta)}{B_-(\beta)}\asymp
 \begin{cases}
 (b_+/b_-)^p & 0\le\beta\le b_-,\\
 (b_+/\beta)^p & b_-\le\beta\le b_+,\\
 1 & b_+\le\beta\le\bb .
 \end{cases}
\end{equation}
Both conclusions extend to the worst expected price.
\end{corollary}
The intermediate interval collapses when $\dlt\le h_0$. For $\dlt/h_0\to\infty$, the more expensive geometry at zero bias tolerates a larger systematic error by a diverging factor.

\newpage
\begin{proof}[Proof of Corollary~\ref{preserve} from Theorem~\ref{main}]
For $\beta\le b_+$, $H=h$ and $T=\max(1,\beta/b_-)$. Hence the upper-side price stays at its ideal order and the lower-side price grows by $T^p$. Their ideal ratio is comparable to $R^p h^\alpha=(b_+/b_-)^p$. For $b_+\le\beta\le\tau$ we have $H=z^a$ and $T=RH^{1/q}\ge1$, so that $T^p=R^pH^\alpha$. The budgets now have the same order, which persists for $\tau\le\beta\le\bb$. This proves \eqref{ratio}. More precisely, for each sign the three successive factors of inflation are
\begin{equation}\label{factors}
 \frac{B_\pm(\beta)}{B_\pm(0)}
 \asymp
 \max\left(1,\frac{\min(\beta,b_+)}{b_\pm}\right)^p
 \max\left(1,\frac{\min(\beta,\tau)}{b_+}\right)^{ap}
 \max\left(1,\frac{\beta}{\tau}\right)^p .
\end{equation}
Indeed $b_-\le b_+\le\tau$, and the three factors follow by dividing the price in each successive interval by its value at the left endpoint. Replacing the exponents $p,ap,p$ all by $1$ makes the product exactly $\max(1,\beta/b_\pm)$. Since all factors are at least one, boundedness is equivalent to $\beta=O(b_\pm)$.

We have $\tau/\bb\to0$, since $\tau\log(R/\tau)\to0$ by \eqref{regime}. Thus $\beta=O(b_\pm)$ implies eventual inclusion under the cap. Conversely, any subsequence above the cap has diverging inflation by monotonicity and the last factor at the cap. The expected-price argument is identical.
\end{proof}

\subsection*{An example with three geometries}
Let $\alpha=4$, $\tau=\delta^{3/4}$, $\dlt=\delta^{1/16}$, and $\beta=\delta^\gamma$ with $\gamma>0$ fixed. For sufficiently small $\delta$, the three bias scales in ascending order are $\delta^{9/8}$ at the center, $\delta^{17/16}$ below it, and $\delta^{15/16}$ above it. The condition $\dlt\le\rho$ alone requires $\delta\le 2^{-400}$. In Figure~\ref{fig:orders}, at fixed risk, the vertical axis is the exponent $\nu$ in $B_e\asymp\delta^{-\nu}$.
\begin{figure}[h!]
\centering
\begin{tikzpicture}[x=24cm,y=9.6cm,font=\small]
\begin{scope}[shift={(-0.7,-2.09)}]
\foreach \y/\str in {2.125/{17/8},2.25/{9/4},2.375/{19/8},2.5/{5/2}}{
  \draw[guides,thin] (.70,\y) -- (1.196,\y);
  \node[left] at (.70,\y) {$\str$};}
\foreach \x/\str in {.75/{3/4},.9375/{15/16},1/{1},1.0625/{17/16},1.125/{9/8}}{
  \draw[guides,thin,densely dashed] (\x,2.09) -- (\x,2.62);
  \node[below] at (\x,2.09) {$\str$};}
\draw[->,ink] (.7,2.09) -- (.7,2.645) node[left] {$\nu$};
\draw[->,ink] (.7,2.09) -- (1.206,2.09) node[right] {$\gamma$};
\draw[ink,line width=1.55pt] (.70,2.60) -- (.75,2.50) -- (.9375,2.375);
\node[ink,above right] at (.787,2.507) {all three};
\draw[sea,line width=1.4pt] (.9375,2.375) -- (1.196,2.375);
\draw[ink,line width=1.15pt,dashed] (.9375,2.375) -- (1.125,2.25) -- (1.196,2.25);
\draw[rust,line width=1.4pt,dash pattern=on 4pt off 2pt on 1pt off 2pt] (.9375,2.375) -- (1.0625,2.125) -- (1.196,2.125);
\node[sea,above left] at (1.196,2.375) {$c_+$};
\node[ink,above left] at (1.196,2.25) {$1/2$};
\node[rust,above left] at (1.196,2.125) {$c_-$};
\foreach \y in {2.375,2.3333333333,2.25}{\fill[ink] (1,\y) circle (1.75pt);}
\end{scope}
\end{tikzpicture}
\caption{Power laws from \eqref{order}. Bias decreases to the right. The leftmost slope is $-2$, followed by $-2/3$ until $\gamma=15/16$. There the upper curve levels off, the central curve continues with slope $-2/3$, and the lower curve changes to slope $-2$. Dots mark $\beta=\delta$.}\label{fig:orders}
\end{figure}

\noindent
At $\beta=\delta$ the exponents for $c_-,1/2,c_+$ are $9/4,7/3,19/8$. Their zero-bias values are $17/8,9/4,19/8$. The respective inflation factors are of orders $\delta^{-1/8}$, $\delta^{-1/12}$ and $1$. Equal orders in the figure do not imply equality of optimal constants.

\newpage
\section{Relation to earlier work and proof strategy}\label{related}

\paragraph{Spectral tests.}
The polynomial model of \cite{p1} compares single actions with lists of actions. Here one action observes one trigonometric mean. In the time-evolution model, \cite{p2} gives the ideal orders away from the transition. The critical analysis in \cite{p3} identifies the width $h_0$ and gives a sufficient condition $\beta\le k_0\delta h$ for a small constant $k_0$ \cite[Corollary~11]{p3}. Corollary~\ref{preserve} shows where this scale is necessary and where there is more room. In particular, the gain on the upper side comes from a test whose sensitivity to a change in each individual mean falls as the bias increases.

\paragraph{Related estimation problems.}
Fourier methods for spectral distribution functions and randomized estimation appear in \cite{lt,wan}. Robust phase estimation for calibration \cite{kly} treats additive errors. Kshirsagar, Katabarwa and Johnson \cite[Theorem~3.1]{kkj} analyze bounded adversarial errors in a phase-estimation algorithm. Other work addresses multiple phases with residual mass \cite{lny} and a time-dependent depolarizing model \cite{ding}. Our hypotheses concern entire probability laws, and the admissible deviations need satisfy no consistency relation across times.

\paragraph{Testing methods.}
Controlled sensing, unequal observation prices and stopped change of measure have an extensive history \cite{nav,nv,vcg,kcg}. For binary simple hypotheses at fixed sample size, \cite{nav} identifies an optimal asymptotic error exponent attained by a single control. Our finite comparison fixes the error and charges total price. It compares a particular two-stage procedure with the optimum at one deterministic time. It leaves open comparison with all predetermined lists of times. Appendix~\ref{variational} adapts convex tests \cite{gjn,bhlp,jn} to a pathwise price bound. We make no exhaustive priority claim.

\paragraph{How the bounds meet.}
The hard pair of \cite{p2,p3} cancels moments near $r$ and $3r$. We spread a shared mass over an interval, bound relative entropy at every action and use a stopped change of measure in Section~\ref{lower}. In the other direction, Sections~\ref{filters}--\ref{large} reduce the absolute coefficient sum of a separating statistic and implement it with a fixed price ceiling. Section~\ref{threshold} treats loss of identifiability. The appendices give variational bounds, discretization and a finite separation.

\paragraph{Uniform estimates.}
We take $R$ sufficiently large that $R\ge2^{30}$, $h_0\le\rho$, $\tau\le h_0^3$, $\delta R^2\le2^{-16}$, and $\tau\le\bb$. These requirements follow from \eqref{regime}, since $\alpha-1-3q=(\alpha^2-4\alpha+6)/\alpha>0$ and $\tau R\le M R^{-p}$. Write
\[
 d_-=(1/2-c)_+,\qquad d_+=(c-1/2)_+ .
\]
When $z\le1$ the choice of $a$ gives the useful balance
\begin{equation}\label{balance}
 (T/R)^q=\max(h_0,(z/H)^q)\le H,\qquad T^p\le R^p H^\alpha .
\end{equation}
Both inequalities are equalities if $H=h_0$ or $H=z^a$. The first follows from $H^{1+q}\ge z^q$, and raising it to power $\alpha$ gives the second.
\newpage
\section{Lower bounds for adaptive observations}\label{lower}
\subsection{Binary loss and a common experiment}
For probability vectors $P_1,P_2$ let $\HH(P_1,P_2)=1-\sum_y\sqrt{P_1(y)P_2(y)}$. For signs with means $m\pm d/2$,
\begin{equation}\label{binary}
 \frac{d^2}{8(1-m^2)}\le\HH(P_1,P_2)\le\frac{d^2}{4(1-m^2)}
 \qquad (|m|<1).
\end{equation}
Indeed $\HH$ is half the squared distance of the square-root probability vectors. Rationalize each difference and bound the squared denominator between the sum of the two probabilities and twice that sum. At $|m|=1$ the laws coincide.

\begin{lemma}[Two bounds for a stopped test]\label{aff}
Fix one law from each class and a legal action kernel under each. Denote the two sign distributions by $P_1,P_2$ at the same action. With $\chi_e=1-2\sqrt{e(1-e)}$, either of the following bounds at every action gives the indicated conclusion.
\begin{equation}\label{tree}
\begin{aligned}
 \HH(P_1,P_2)\le J P(t)&\ \Longrightarrow\ B_e(\beta)\ge E_e(\beta)\ge\chi_e/J,\\
 \KL(P_1\Vert P_2)\le J P(t)&\ \Longrightarrow\ B_e(\beta)\ge E_e(\beta)\ge
 \kl(1-e,e)/J .
\end{aligned}
\end{equation}
Here $\KL$ is relative entropy with natural logarithms and $\kl$ its Bernoulli form.
\end{lemma}
\begin{proof}
Include the common private tape in the transcript. At any finite depth pad a stopped history with a common symbol. The observer's action is the same under both laws on each shared history. A finite expected cost forces almost sure stopping since every observation costs at least one.

For the first inequality, subtract successive affinities. On a live node the drop is the one-shot loss times the geometric mean of the two node probabilities, conditionally on the tape. Bound that weight by the arithmetic mean and integrate over the tape. The cumulative loss is at most $J$ times the average of the two expected prices. Coarsening the transcript to a decision cannot increase loss. Assign a default answer to paths still live at the cutoff and pass to the limit. With errors $a,b\le e$ the limiting decision affinity is $\sqrt{(1-a)b}+\sqrt{a(1-b)}\le2\sqrt{e(1-e)}$, by monotonicity for $a+b<1$.

For the second inequality the chain rule bounds transcript relative entropy by $J$ times expected price under the first law. Apply data processing to the event of deciding $\A$ by the cutoff and use lower semicontinuity in the limit, as in a stopped change of measure \cite{kcg}. The two limiting probabilities are at least $1-e$ and at most $e$, respectively. Their divergence is at least $\kl(1-e,e)=(1-2e)\log((1-e)/e)\gtrsim_{e_0}\log(1/e)$.
\end{proof}

\paragraph{Masking a gap.}
For the symmetric lifts of laws on $[0,1]$ (assign the two signs equal probability), a phase multiplies each nominal mean by $\cos\phi$. If $d$ is the signed gap at phase zero, keep its midpoint and use the reduced gap
\begin{equation}\label{mask}
 d'=\operatorname{sgn}(d)(|d|-2\beta)_+ .
\end{equation}
Each mean moves by at most $\beta$ and stays in $[-1,1]$. At any phase multiply the two modified means by $\cos\phi$. This is a common random sign flip and contracts both divergences by data processing. Thus it suffices to bound the divergence at phase zero. Both rules are fixed for all actions before any policy is chosen.

\newpage
\subsection{Relative entropy and a baseline pair}
Write $P_x$ for a sign law of mean $x$. For $0<\sigma\le1$, $|y|<1$ we will use
\begin{equation}\label{fractional}
 \KL(P_x\Vert P_y)\le \frac{|x-y|^{1+\sigma}}{\sigma(1-|y|)^\sigma}.
\end{equation}
Indeed $(1+v)\log(1+v)-v$ is at most $v^2$ on $[-1,0]$ by $\log(1+v)\le v$, with the endpoint taken by continuity. On $[0,\infty)$ integrate $\log(1+v)\le v^\sigma/\sigma$, which follows by integrating $1/(1+v)\le v^{\sigma-1}$. Thus the expression is bounded by $|v|^{1+\sigma}/\sigma$ throughout. Apply this with $v=P_x/P_y-1$ at each sign, multiply by $P_y$ and sum. Each probability under $P_y$ is at least $(1-|y|)/2$ and the absolute difference is $|x-y|/2$ per coordinate.

For $R$ large take the symmetric lifts of the uniforms on $[r-2\delta,r-\delta]$ and $[r,r+\delta]$. Put $w=t\delta$, $\theta=t(r+\delta/2)$ and $\sinc x=\sin(x)/x$ continuously extended at zero. The phase-zero means are
\[
 m_A=\sinc(w/2)\cos(\theta-2w),\qquad m_B=\sinc(w/2)\cos\theta .
\]
The magnitude of their difference is at most $2w$, so \eqref{mask} removes it for $t\le k$. Let $\widetilde m_B$ be the modified second mean. It retains weight at least $1/2$ on the original mean, hence
\begin{equation}\label{floorbase}
 1-|\widetilde m_B|\ge(1-|m_B|)/2,\qquad
 1-|\sinc(v/2)|\gtrsim\min(v^2,1).
\end{equation}
The latter estimate follows by Taylor expansion at zero, strict inequality away from zero, continuity and decay. For $0<w\le1$ the denominator $1-|\widetilde m_B|$ is bounded below by a constant times $w^2+\sin^2\theta$. The gap is at most $2w|\sin\theta|+2w^2$. For $w\ge1$ the denominator stays bounded below. Hence \eqref{fractional} at $\sigma=1$ bounds relative entropy by $Cw^2$ throughout, with zero loss at time zero. Taking the supremum of $t^2/P(t)$ over $t>k$ gives
\begin{equation}\label{simple}
 E_e(\beta)\gtrsim\delta^{-2}\log(1/e)\max(1,k)^p .
\end{equation}

\paragraph{Dependence on the transition.}
This baseline bound does not depend on $c$. To capture the transition we need a cancellation that depends on how much room remains beyond $3r$. A common continuous component in the next construction prevents a deterministic response at long resonant times.

\newpage
\subsection{A pair with a shared continuous component}
To exploit the geometry we recall the two clusters from \cite[Section~3]{p3}. Write $D_y$ for a unit atom and $\mathcal R$ for reflection through zero. For $0<u\le1/4$ with $u\ge h_0$ and $uR\ge1024$, set
\[
 \ell=64/(uR),\qquad \lambda=\delta/\ell=u\tau/64,\qquad p_0=u\tau/4.
\]
In local coordinates define the signed measures
\begin{equation}\label{clusters}
\begin{aligned}
 U&=(-3\lambda-2\lambda^2)D_0+(4\lambda+4\lambda^2)D_{\ell/2}
              -(\lambda+2\lambda^2)D_\ell,\\
 N_0&=D_{-\delta}-D_0+U,\qquad
 F_0=-\mathcal R U+Q(D_{-S}-D_S).
\end{aligned}
\end{equation}
The two choices for the correction $Q(D_{-S}-D_S)$ are given below. Use a row only under the indicated condition, so that $S\le s$. Write $\kappa=\delta-2QS$.
\begin{center}
\begin{tabular}{@{}lllll@{}}
\toprule
Correction & Condition & $RS$ & $Q$ & $\kappa/\delta$\\
\midrule
Partial & $c\ge1/2-u/4$ & $1/2-u/4$ & $(1-u)\tau$ & $3u/2-u^2/2$\\
Exact   & $c\ge1/2+u$   & $1/2+u$   & $\delta/(2S)$ & $0$\\
\bottomrule
\end{tabular}
\end{center}

Translate $N_0$ by $r$ and $F_0$ by $3r$ and add them. Let $Z_+,Z_-$ be the Jordan parts of the result and $M_0$ their common mass. For $W_0=(1-p_0)/M_0$ let $U_R$ be the uniform probability law on $[r,r+1/R]$. Use the magnitude laws
\[
 W_0Z_+ + p_0 U_R,\qquad W_0Z_- + p_0 U_R.
\]
The clusters are disjoint, since $\delta,S\le\ell\le1/16$. Their translated supports are in $[0,1]$, with all atoms at or above $r$ except the positive unit atom at $r-\delta$. The negative part has mass at least one at $r$. Moreover
\[
 1\le M_0\le1+\|U\|_{\rm TV}+Q,\qquad
 \|U\|_{\rm TV}=8\lambda(1+\lambda)\le u\tau/4 .
\]
Here total variation sums absolute masses. Both rows have $Q\le(1-u)\tau$. Thus $W_0\ge1-\tau$ and the lifts are admissible.

Direct substitution gives moments of orders $0,1,2$ equal to $(0,\delta,-\delta^2)$ for $U$, $(0,0,0)$ for $N_0$, and $(0,\kappa,\delta^2)$ for $F_0$. Folding the two local measures under $x\mapsto|x|$ cancels the two copies of $U$ and the odd correction, leaving $D_\delta-D_0$.

\paragraph{A resonance that rules out a shortcut.}
Replacing $U_R$ by a single atom at $r+1/R$ would suffice for an affinity estimate, but could give infinite directed divergence. Take $\alpha=4$, $R=2^j$, $j\ge52$, $\tau=R^{-3}$, $u=2^{-25}$, $c=1/2-u/4$ in the partial correction. For $m=3R\cdot 2^{27}$ the quantities $mr,mS,m\ell/2,m/R$ are integers, whereas $0<m\delta<1$. At $t=2\pi m$ and zero phase the atomic second law would give $+1$ surely, while the first law has positive probability of $-1$ at zero bias. The common uniform component has mean zero at this time. This example concerns the change of divergence only.

\newpage
\subsection{What bias can hide at short times}
\begin{lemma}[Relative entropy after masking]\label{masked}
For a given correction, let $J_\beta(u)$ be the supremum over $(t,\phi)$ of the relative entropy of the first sign law with respect to the second, divided by $P(t)$, after \eqref{mask} and the common phase flip. For the partial correction,
\begin{equation}\label{costpair}
 J_\beta(u)\ \lesssim_\alpha\ \delta^2\big[(uR)^{-p}+\tau/u+
                 u^2\max(1,k/u)^{-p}\big].
\end{equation}
For the exact correction one can omit the last term.
\end{lemma}
\begin{proof}
Write $\theta=tr$, $v=t/R$, $w=t\delta=\tau v$. The second law has mass at least $W_0$ at $r$ and its uniform component has mean $\sinc(v/2)\cos(\theta+v/2)$. By \eqref{floorbase},
\begin{equation}\label{floors}
 1-|\widetilde m_B|\gtrsim\sin^2\theta+u\tau\min(v^2,1).
\end{equation}
For $t>0$ this is positive. At time zero both kernels agree. Put $C_N+iS_N=W_0\int e^{itx}\dd N_0(x)$, and likewise for $F_0$. Folding gives $C_N+C_F=W_0(\cos w-1)$. Translation gives the unmasked gap $X+Z$, with
\begin{align*}
 X&=4\cos\theta\sin^2\theta\, C_N-\sin\theta\,S_N-\sin(3\theta)\,S_F,\\
 Z&=W_0\cos(3\theta)(\cos w-1).
\end{align*}
The absolute offset moments of orders one and three are at most $17\delta$ and $17\delta\ell^2$ for either cluster, since $\ell\|U\|_{\rm TV}\le16\delta$ and $2QS\le\delta$. Expand the exponential for $N_0$ through order two and the sine for $F_0$ through order one. Combining the cubic remainders with the linear absolute moment bound yields
\[
 |X|\le C|\sin\theta|w\min(1,(t\ell)^2)+4|\sin\theta||\kappa|t,\qquad |Z|\le w^2/2 .
\]
The last term of the $X$ bound is at most $6|\sin\theta|u w$, so for $t\le k/(3u)$ it disappears by \eqref{mask}. The remaining gap is bounded by three times the largest surviving term.

If a sine term dominates, take $\sigma=1$ in \eqref{fractional} and use \eqref{floors}. The sine cancels unless zero, when the term vanishes. The corresponding time bounds are
\[
 \sup_{t\ge0}\frac{t^2\min(1,(t\ell)^4)}{P(t)}\le\ell^p,\qquad
 \sup_{t>k/(3u)}\frac{t^2}{P(t)}\le3^p\max(1,k/u)^{-p}.
\]
For the first split at $1$ and $1/\ell$ and use $6-\alpha\ge0$.

If the $w^2/2$ term dominates and $v\le1$, the same quadratic bound costs at most $C\tau^3 v^2/(uP(t))\le C\delta^2\tau/u$. For \emph{all} $v\ge1$ take $\sigma=\min(1,p/2)$. By \eqref{fractional} the priced divergence is at most
\[
 \frac{C}{\sigma}\frac{w^{2+2\sigma}}{(u\tau)^\sigma (Rv)^\alpha}
 =\frac{C}{\sigma}\delta^2 R^{-p}(\tau/u)^\sigma v^{2\sigma-p}
 \lesssim_\alpha\delta^2 R^{-p}.
\]
Here $\tau\le u$, and $2\sigma-p\le0$. This covers arbitrarily long times and shows explicitly why this estimate loses uniformity as $\alpha\downarrow2$.
\end{proof}
\newpage
\subsection{Selecting the correction}
For $h_0\le u\le1/4$, the term $\tau/u$ in \eqref{costpair} is absorbed by $(uR)^{-p}$. Indeed the ratio is at most $M R^{-1}u^{\alpha-3}$. For $\alpha<3$ use $u\ge R^{-q}$ and $q(3-\alpha)<1$.

Let $z\le1$. If $H=d_+\ge h_0$, take the exact correction with $u=d_+$. Then $J_\beta\lesssim\delta^2(RH)^{-p}$ as required. In the remaining cases with $H\le1/16$, take
\[
 u=\max(H,4d_-)\in[H,4H].
\]
The partial correction is admissible since $uR\ge Rh_0=R^{2/\alpha}\ge1024$ and $c\ge1/2-u/4$. From \eqref{balance},
\[
 (uR)^{-p}\le(RH)^{-p}\le H^2/T^p,\qquad
 u^2\max(1,k/u)^{-p}\lesssim H^2/T^p .
\]
Lemma~\ref{aff} now gives the lower-side bound, and the upper-side one too when $H=h_0$ or $H=z^a$. If $1/16<H\le1$, then $z\ge(1/16)^{1/a}$. Both right sides in \eqref{order} are comparable to $k^p$, so \eqref{simple} suffices. The same bound covers $z\ge1$. This proves the lower bounds even for worst expected price.

\section{Constructing the local statistic}\label{filters}
For the local upper bound it suffices to handle $0\le z\le\eps=\rho^{1/a}$. Section~\ref{large} treats the complementary range. Here $H\le\rho$. Define
\begin{equation}\label{degrees}
 w=\max(d_+,(T/R)^q),\qquad
 N=\lceil 65536 Rw\rceil,\qquad L=\lceil16T\rceil .
\end{equation}
By \eqref{balance}, $h_0\le w\le H$ and $\max(d_-,w)=H$. Also $N\ge128$, $Ns<1/256$, and $L/R\le17\cdot 2^{-30}$, since $T/R\le\max(R^{-1},\rho^{1/q})$ and $q\le2/3$.

For a finite trigonometric series let $\norm{\cdot}$ be the sum of absolute complex Fourier coefficients, including the constant. It is submultiplicative by convolution and equals the absolute cosine coefficient sum for an even real series. Use the normalized Fej\'er polynomial
\begin{equation}\label{fejer}
 J_m(v)=\left|\frac1m\sum_{j=0}^{m-1}e^{ijv}\right|^2
       =\left(\frac{\sin(mv/2)}{m\sin(v/2)}\right)^2,\qquad
 b_{m,j}=\frac{(m-|j|)_+}{m^2}.
\end{equation}
The continuous extension is one at multiples of $2\pi$. The coefficients $b_{m,j}$ are nonnegative and sum to one.

\paragraph{Why two degrees are needed.}
A sharper correction at $x=1$ can increase the separation of the two classes, but it also calls for more expensive measurements. The other degree, $L$, reduces the coefficient sum multiplying the bias. We will balance the cost of these operations. We first recall the alignment of a third degree, fixed at order $R$ by the geometry.

\newpage
\subsection{Aligning the Fourier tail}
Write $b=\pi/(2r)\in(4,7)$, $\theta=b(r-x)$ for a magnitude $x\in[0,1]$, and
\begin{equation}\label{taildef}
 \begin{gathered}
 q_j=\frac4{\pi(4j^2-1)},\qquad Q_n(\theta)=\sum_{j=1}^n q_j(1-\cos(2j\theta)),\\
 F(\theta)=\sin\theta+Q_n(\theta),\qquad E_n(\theta)=|\sin\theta|-Q_n(\theta).
 \end{gathered}
\end{equation}
Integration against $\cos(2j\theta)$ on $[0,\pi]$ gives coefficients $-q_j$ for $|\sin\theta|$. Their absolute sum telescopes to the constant $2/\pi$. Thus $E_n$ is the nonnegative tail of the displayed series for $Q_n$.

\begin{lemma}[Alignment, adapted from {\cite[Section~4]{p3}}]\label{alignment}
There is a choice $n\asymp R$ with $m=n+1/2$ such that
\begin{equation}\label{align}
 \sup_\theta E_n(\theta)\le E_n(bs)+O(R^{-3}),\qquad
 E_n(bs)\ge1/(3m),\qquad F'(\theta)\ge1/2\quad(0\le\theta\le bs).
\end{equation}
\end{lemma}
\begin{proof}
Put $I(y)=\int_1^\infty\sin^2(yv)v^{-2}\dd v$ for $y\ge0$. For $y>0$, integration by parts yields
\[
 I(y)=\sin^2 y+y(\pi/2-\Si(2y)),\quad
 I'(y)=\pi/2-\Si(2y),\quad I''(y)=-\sin(2y)/y ,
\]
where $\Si(x)=\int_0^x(\sin u)/u\dd u$. For the integral to infinity insert $e^{-\lambda u}$, integrate the cosine transform in the frequency to obtain $\arctan(1/\lambda)$, then let $\lambda\downarrow0$ using the uniform Dirichlet tail bound.

On $(0,\pi/2)$, $I'$ decreases strictly, with $I'(1/2)>0>I'(1)$ and $I(1)>2/3$. For the latter two estimates use $1.605<\Si(2)<1.606$ and $\sin1>0.8414$ by the alternating series, with $3.14159<\pi<3.14160$. On $[\pi/2,\pi]$ the function is convex. For $y\ge\pi$, integrating the cosine tail by parts gives $I(y)\le1/2+1/(2y)<2/3$. Hence the unique global maximum is at $y_*\in(1/2,1)$ with $\Si(2y_*)=\pi/2$.

Take $n=\lfloor y_* /(bs)\rfloor$. Then $mbs=y_*+O(1/m)$. For $0\le y\le16$ the midpoint rule at the points $j/m$, $j>n$, gives
\[
 mE_n(y/m)=\frac2\pi I(y)+O(m^{-2}).
\]
Indeed, replacing $4j^2-1$ by $4j^2$ costs $O(m\sum_{j>n}j^{-4})$. The cells of width $1/m$ cover $[1,\infty)$. The error on each is bounded by $(8m^2)^{-1}$ times the integral of the absolute second derivative of $v\mapsto\sin^2(yv)/v^2$ there, whose integral over the whole ray is uniformly bounded for these $y$.

By symmetry only $0\le\theta\le\pi/2$ matters. For $\theta\ge16/m$, telescoping the constant tail and summing the cosine tail by parts give
\[
 mE_n(\theta)\le1/\pi+1/[\pi(m+1)\sin\theta]\le1/\pi+1/32.
\]
Here the geometric partial sums have size at most $1/\sin\theta$. The bound is strictly below $2I(y_*)/\pi$. Since $I'(y_*)=0$, rounding costs $O(m^{-2})$ in the scaled maximum. This proves the first two estimates. Finally $2nbs\le2y_*<\pi$, so every term of $Q_n$ has nonnegative derivative on $[0,bs]$ and $\cos\theta\ge1/2$ there.
\end{proof}

\newpage
\subsection{An endpoint correction with bounded coefficient sum}
The correction in \cite{p3} has a logarithmic coefficient estimate. To obtain a bound uniform in its degree, put $\xi=1+1/N$ and set
\begin{equation}\label{endfunc}
 V(x)=J_N(\xi-x)+J_N(\xi+x),\qquad
 W(x)=\frac{V(x)}{V(1)}
      \left(\frac{\cos x-\cos r}{\cos1-\cos r}\right)^2 .
\end{equation}
The shift places the peak of the first polynomial just beyond the endpoint. It supplies a one-sided slope of order $N$ at $1$, while reflection makes the result even.

\begin{lemma}[Endpoint bounds]\label{end}
The even cosine polynomial $W$ has degree at most $N+1$, $W(1)=1$, and on $[0,1]$ satisfies
\begin{equation}\label{endbound}
 \begin{gathered}
 0\le W(x)\le 1-\tfrac1{128}\min(1,N(1-x)),\\
 W(x)\le\tfrac{25}4(x-r)^2,\qquad |W'(x)|\le23N,\qquad \norm W\le56 .
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
First $V(1)\ge J_N(1/N)\ge(23/24)^2>9/10$ by the sine series. On $1-1/N\le x\le1$ let $v=\xi-x\in[1/N,2/N]$. Since $\sin u\ge u/3$ on $[0,2]$ and $\sum_j b_{N,j}j^2=(N^2-1)/6$, differentiation of the Fourier sum gives
\[
 -J_N'(v)\ge v(N^2-1)/18\ge N/24.
\]
At the reflected argument $\xi+x\in[2,2+1/N]$, the sine quotient in \eqref{fejer} gives $|J_N'(\xi+x)|\le2/N+8/N^2\le3/N$ since $\sin((\xi+x)/2)\ge1/2$. Thus $V'(x)\ge N/32$. Integrating and using $V(1)\le2$ gives the required deficit for $V(x)/V(1)$ there.

If $x\le1-1/N$, then $\xi-x\in[2/N,\pi]$. On $[2/N,4/N]$, monotonicity of $\sin u/u$ on $[1,2]$ and the sine lower bound in the denominator give
\[
 J_N(\xi-x)\le \left(\frac{\sin1}{1-2/(3N^2)}\right)^2<3/4 .
\]
On $[4/N,\pi]$, $\sin(v/2)\ge v/\pi$ gives $J_N(v)\le\pi^2/16<3/4$. The reflected term is at most $\pi^2/N^2$ since its argument lies in $[1,\pi]$. These estimates prove the deficit away from the endpoint.

The squared cosine factor lies in $[0,1]$ because $2\cos r\ge1+\cos1$. Since $\cos r-\cos1>2/5$, this factor is at most $25(x-r)^2/4$, its derivative has magnitude at most $5$ and its Fourier norm is at most $25$. Now use $\norm V\le2$ and $|V'|\le2N$ to obtain all assertions.
\end{proof}

\paragraph{The statistic.}
Let $A_s=F(bs)=2\sin(bs)-E_n(bs)$, so $2s\le A_s\le14s$. Define
\begin{equation}\label{stat}
 D_L(\theta)=1/L+(1-1/L)J_L(2\theta),\qquad
 G(x)=D_L(\theta)F(\theta)-A_sW(x).
\end{equation}
Only $F$ is multiplied by the window. Thus the statistic uses a sum of two separate frequency lists. The constant $1/L$ keeps the low interval visible even at zeros of the kernel.
\newpage
\subsection{Separation on the full intervals}
Whenever a statistic has argument $x\in[0,1]$ we evaluate it at the magnitude of the spectral variable. Write $\mu G=\int G(|x|)\dd\mu(x)$.
\begin{lemma}[Uniform gap]\label{gap}
For all sufficiently large $R$ in the local range $z\le\eps$,
\begin{equation}\label{sign}
 \inf_{\mu\in\A}\mu G\ge 8\delta H,\qquad \sup_{\mu\in\B}\mu G\le0 .
\end{equation}
\end{lemma}
\begin{proof}
\emph{High interval.}
For $r\le x\le3r$ we have $\theta\in[-\pi,0]$, hence $F=-E_n\le0$. For $3r\le x\le1$, periodicity and reflection give $F(\theta)=F(b(x-3r))\ge0$. Here $D_L\le1$. By \eqref{align} and \eqref{endbound}, $F(b(x-3r))-A_s W(x)$ has derivative at least $b/2-46bsN>0$, using $A_s\le2bs$. Its value at $1$ is zero. This proves the high-side estimate.

\emph{Unrestricted contamination.}
For $x\le3r$, $D_LF\ge-\sup E_n$ and $1-x\ge s$. The endpoint deficit gives
\begin{equation}\label{global}
 G(x)\ge-2\sin(bs)+Ns^2/64-O(R^{-3}).
\end{equation}
Indeed $A_s Ns/128\ge Ns^2/64$. For $x\ge3r$, $G\ge-A_s$ and the same bound follows from $E_n(bs)\ge1/(3m)\ge bs/6\ge Ns^2/64$. Here $mbs<2$ for large $R$.

\emph{Low interval.}
For $y=r-x\ge\delta$ we have $\theta=by\in(0,\pi/2]$. When $\theta\le1/(4L)$ the inequality $D_L\ge 1-L^2\theta^2/3$ follows from the sine quotient. Using $Q_n\ge0$ gives
\[
 G(x)\ge by-\tfrac12 L^2 b^3 y^3-88s y^2 .
\]
The derivative of the right side in $y$ is at least $b(1-3/32)-176sy>0$. When $\theta\ge1/(4L)$ we have $D_L\sin\theta\ge by/(2L)$ and $88sy^2\le by/(4L)$ by \eqref{degrees}. Therefore $G\ge1/(16L^2)\ge b\delta$ using $\delta R^2\le2^{-16}$. Combining both parts,
\[
 G(x)\ge b\delta-172L^2\delta^3-88s\delta^2 \qquad (0\le x\le r-\delta).
\]

\emph{Averaging.}
The bound in \eqref{global} is negative. Give it weight $\tau$ and the low bound weight $1-\tau$. Since $c\ge1/4$ and $\tau s=c\delta$, for $\mu\in\A$ this gives
\[
 \mu G\ge b\delta(1-2c)+\frac{\delta N}{1024R}
 -O\big(\delta(\tau+L^2\delta^2+s\delta+R^{-2})\big).
\]
The parenthesis is $o(h_0)$ uniformly since $L\le R$, $\tau\le h_0^3$ and $q\le2/3$. Absorb it into half the positive correction using $N/R\ge65536h_0$. The result is at least
\[
 \delta(8d_- -14d_+ +N/(2048R))
 \ \ge\ \delta(8d_-+18w)\ \ge\ 8\delta H .
\]
This proves \eqref{sign} over both continuous classes.
\end{proof}

\newpage
\subsection{Reducing the absolute weight of observed means}
The separation in \eqref{sign} is useful if its measurement error remains small compared with $\delta H$. The absolute weight must be counted after combining like frequencies.

\begin{lemma}[Summed weights]\label{weights}
The odd and even parts in the angular variable satisfy
\begin{equation}\label{norms}
 \norm{D_L\sin\theta}\le2/L,\qquad \norm{D_L Q_n}\le6/L.
\end{equation}
There are real coefficients $C_j$ such that for each fixed $\eta>1$,
\begin{equation}\label{mom}
 D_L Q_n=\sum_{j=1}^{n+L}C_j(1-\cos(2j\theta)),\qquad
 \sum_j |C_j|j^\eta\lesssim_\eta R^{\eta-1}.
\end{equation}
In the implementation of $G$ the sum of absolute weights multiplying observed signs is at most $9/L$. The predictable error from bias is at most $9\delta H/16$ on every path.
\end{lemma}
\begin{proof}
For the triangular sequence $b_{L,j}$ on the integer lattice the first difference has $\ell^1$ norm $2/L$, while the centered second difference has norm $4/L^2$, from its three changes of slope at $-L,0,L$. A centered second difference of step $j$ is a sum of $j^2$ translations of the unit one, by factoring the forward and backward differences.

In the product $J_L(2\theta)\sin\theta$ the two shifts by $\pm1$ differ by one step of the even lattice. The factor $1/2$ in the sine and the constant floor of $D_L$ give the first inequality in \eqref{norms}. For the even product the triangle inequality and the step-$j$ bound give
\[
 \norm{D_L(1-\cos(2j\theta))}\le2\min(1,j^2/L^2)+2/L.
\]
Using $\sum q_j\le1$, $q_j\le j^{-2}$ and splitting at $L$ gives the second inequality in \eqref{norms}. In detail the first term contributes at most $2/L$ on either side of the split, and the floor at most $2/L$ in total.

The product vanishes at $\theta=0$, which fixes its constant term in \eqref{mom}. Its coefficients need not be positive. For $j\le2L$ the weighted sum is bounded by $(2L)^\eta 6/L$. When $j>2L$, the constant in $Q_n$ makes no contribution. Convolution with the nonnegative coefficients of $D_L$ of total mass one samples only indices at least $j/2$. Thus $|C_j|\lesssim j^{-2}$ there, and summing to $n+L=O(R)$ proves \eqref{mom}.

In the original variable the odd sines of $\theta$ become signed cosines of odd multiples of $bx$. The even terms satisfy $\cos(2j\theta)=(-1)^j\cos(2jbx)$. We retain known constants exactly. The endpoint term adds at most $A_s\norm W\le588/R\le1/L$, using $c\le3/4$. The total drift is at most $9\beta/L\le9\delta H/16$ since $L\ge16T$.
\end{proof}

\paragraph{Role of the absolute sum.}
The error at one frequency can have the opposite sign to the error at the next one. The $\ell^1$ bound survives even if every such choice increases the estimate. The weighted moment bound serves a different purpose. It limits what must be spent on variance at high frequencies.

\newpage
\section{A schedule attaining the local bound}\label{localcost}
In this section and the next we first target a conditional error at most $e_{\rm b}=1/8$ per complete block, after any prior history. We then amplify to risk $e$.

\paragraph{Screen at time one.}
Estimate $m_1=\mu(\cos x-\cos r)$ by averaging signs at time one and phase zero and subtracting $\cos r$. Use $\lceil192/(e_{\rm b}\tau^2)\rceil$ observations. After centering each sign by its actual conditional mean, the average has variance at most the reciprocal count by orthogonality of martingale differences. Thus with probability at least $1-e_{\rm b}/3$ its magnitude is at most $\tau/8$. Predictable drift is at most $\beta\le\eps\tau\le\tau/8$. Call the resulting accuracy of $\tau/4$ a successful screen.

Declare $\A$ if the estimate exceeds $\tau$ and $\B$ if it is below $-\tau(\cos r-\cos1)-\tau$. Otherwise continue. On a successful screen, either terminal decision is correct. Indeed under $\B$ the difference is nonpositive, and under $\A$ its expected negative part is at most $\tau(\cos r-\cos1)$. For any fixed law admitting a successful continuation we therefore have $\mu|\cos x-\cos r|\lesssim\tau$, by controlling the other part with the two screen bounds. For magnitudes $0\le x\le1$,
\[
 |\cos x-\cos r|\ge (x+r)|x-r|/\pi\ge |x-r|/32
\]
by integrating $\sin u\ge2u/\pi$. Hence $\int ||x|-r|\dd\mu(x)\lesssim\tau$. This is a property of the fixed law, valid for every later observation on that continuation.

\paragraph{Variance and allocation.}
For the $j$th term of \eqref{mom} take $X_j=1-(-1)^jY$ at time $2jb$ and phase zero. Its nominal mean is $\mu(1-\cos(2j\theta))$. Since $X_j^2=2X_j$ and $\sin^2 u\le |u|$, its actual conditional second moment is at most $Cj\tau+2\beta\lesssim j\tau$. Ordinary signs for the odd part and for $W$ have second moment one.

For each nonzero term let $a_i$ be its coefficient, $V_i>0$ a conditional second moment bound and $P_i$ a price bound. By \eqref{norms}, \eqref{mom} at $\eta=(\alpha+1)/2$, and \eqref{endbound},
\begin{equation}\label{allocation}
 S=\sum_i |a_i|\sqrt{V_iP_i}
 \lesssim L^{\alpha/2-1}+\sqrt{\tau}\,R^{(\alpha-1)/2}+N^{\alpha/2}/R .
\end{equation}
Indeed the highest odd degree is $2L-1$ and the endpoint coefficient sum is $O(1/R)$. The middle term is at most $\sqrt M$. For $g=\delta H$ take
\[
 n_i=\left\lceil\frac{3S|a_i|}{e_{\rm b}g^2}\sqrt{V_i/P_i}\right\rceil
\]
shots and use their average in term $i$. Conditional on any successful continuing history, the centered error has variance at most $\sum_i a_i^2 V_i/n_i\le e_{\rm b}g^2/3$. Its magnitude exceeds $g$ with probability at most $e_{\rm b}/3$. Adding the drift from Lemma~\ref{weights}, a threshold of $4g$ separates \eqref{sign} on success. The entire list can be measured irrespective of the screen.

\paragraph{Rounding.}
There are $O(R)$ terms with time $O(R)$. Including the screen and every ceiling, total price is at most a constant times
\[
 \tau^{-2}+\frac{T^p+1+N^\alpha/R^2}{\delta^2 H^2}+R^{\alpha+1}
 \ \lesssim\ \frac{R^p w^\alpha}{\delta^2H^2}.
\]
Use $\delta^2 R^{\alpha+1}\le M\tau$, $R^p w^\alpha\ge T^p\ge1$ and $N\asymp Rw$. For $c\le1/2$ we have $w=(T/R)^q$, and for $c\ge1/2$ we have $w=H$. This is \eqref{order} locally.
\newpage
\section{Larger biases and expected prices}\label{large}
For $z\ge\eps$ we can use a separate construction. For each integer $l\ge1$ let
\[
 g_l(x)=(\cos x-\cos r)\,[J_l(x-r)+J_l(x+r)].
\]
This even polynomial of degree at most $l$ is nonpositive on $[r,1]$ and nonnegative on $[0,r]$. Its norm is at most $4/l$. Indeed at $v=x-r$ expand $\cos(v+r)-\cos r$ using the differences $e^{\pm iv}-1$. Each first difference of the triangular coefficients has norm $2/l$, and the reflected translate has the same bound. For $0\le y=r-x\le1/l$, $J_l(y)\ge(23/24)^2\ge1/2$ and $\cos x-\cos r\ge(r+x)y/\pi\ge y/16$, so $g_l(x)\ge y/32$.

Take $K$ to be the smallest power of two at least $2^{14}\max(k,R)$ and set $m_K=1+\log_2 K$. Then $\delta K\le 2^{15}\bb\le1$ for sufficiently large $R$ and $m_K\le1+\log_2(1/\delta)$. Use
\begin{equation}\label{dyadic}
 G_{\rm big}=g_K+\delta\sum_{l=1,2,4,\ldots,K} l g_l .
\end{equation}
For $\delta\le y\le1/K$, the first term is at least $\delta/32$. For $1/K\le y\le r$ pick a dyadic $l\le K$ with $1/2\le ly\le1$. Its term is at least $\delta/64$. Thus the low interval is covered. The sum of the block norms is at most $4/K+4\delta m_K$, whose product with either $\tau$ or $\beta$ is at most $\delta/2048$. Consequently
\[
 \inf_{\mu\in\A}\mu G_{\rm big}\ge(1-\tau)\delta/64-\delta/2048,\qquad
 \sup_{\mu\in\B}\mu G_{\rm big}\le0 .
\]
With $\tau\le1/4$, drift at most $\delta/2048$ and centered error at most $\delta/512$, a threshold of $\delta/128$ works since $3/256-2/2048-1/512>1/128$.

\paragraph{Sampling a block.}
Include each constant exactly. Within each nonzero block draw a fresh frequency with probabilities proportional to the absolute nonconstant coefficients. Return the observed phase-zero sign times the sign of the coefficient and their absolute sum $b_i$. Conditional on the past before the draw, the second moment is $b_i^2$ and the drift is at most $\beta b_i$, even for an action-dependent response. Each price is at most $l^\alpha$. The sum in the allocation rule of Section~\ref{localcost} is bounded by
\[
 S_{\rm big}\le4K^{\alpha/2-1}+4\delta\sum_{l=1,2,4,\ldots,K}l^{\alpha/2}
 \ \lesssim\ K^{\alpha/2-1}.
\]
With target $\delta/512$ the pathwise price is $O(\delta^{-2}S_{\rm big}^2+K^\alpha)=O(\delta^{-2}K^p)$ since $\delta K\le1$. If $\eps\le z\le1$, $H\in[\rho,1]$, $T\asymp R$ and $K\asymp R$. A deterministic allocation to the individual coefficients has at most the same weighted sum, and the rounding cost $O(K^{\alpha+1})$ is absorbed since $\delta^2 R^3\le M\tau$. For $z\ge1$, $K\asymp k$. This finishes the pathwise upper bounds.

\paragraph{Amplification under conditional bias.}
In both constructions a block errs with conditional probability at most $1/8$ given every prior history. Use the smallest odd $m\ge 2\log_2(1/e)$ and take a majority. By iterated conditioning any prescribed $j$ blocks all fail with probability at most $8^{-j}$. Hence the error is at most $2^m 8^{-m/2}=2^{-m/2}\le e$. Fresh random choices suffice. The bias need not be independent across blocks. This multiplies the pathwise upper price by $O(\log(1/e))$ and proves Theorem~\ref{main}, since $E_e\le B_e$.

\newpage
\section{The boundary of identifiability}\label{threshold}
The two scales $b_-,b_+$ concern the cost relative to the ideal experiment. There is a separate question of whether testing is possible at any price. For the classes \eqref{classes} at fixed geometry, define
\begin{equation}\label{d}
 D=\min_{\mu\in\A,\,\nu\in\B}\sup_v |m_\mu(v)-m_\nu(v)|.
\end{equation}
Probability measures on a compact interval are weakly compact. The classes are weakly closed by the closed-set inequality for weak convergence. Each action gives continuous means, so the supremum is lower semicontinuous and the minimum is attained.

\begin{theorem}[Feasibility]\label{criterion}
Under \eqref{classes}--\eqref{model} and $\alpha>0$, testing at fixed risk $e<1/2$, $e>0$, with finite pathwise cost is possible exactly when $\beta<D/2$. For $0<\delta\le1/16$,
\begin{equation}\label{logscale}
 \frac{5}{32(1+\log\lceil64/\delta\rceil)}
 \ \le\ \frac D2\ \le\ \frac3{\log(1/(8\delta))}.
\end{equation}
Here and below $\log$ without a subscript is natural.
\end{theorem}
\begin{proof}
For $\beta\ge D/2$ take a minimizing pair and use its common midpoint at every action under both laws. These legal kernels produce identical transcripts, including randomized stopping and the decision. The errors sum to one.

For $\beta<D/2$ choose $\eta>0$ with $2\beta+4\eta<D$. The open sets of pairs whose mean gap at a given action exceeds $2\beta+4\eta$ cover the compact product. A finite subcover supplies $K$ actions. At each, take $\lceil K/(e\eta^2)\rceil$ repetitions. By conditional centering, Chebyshev's inequality and a union bound, all estimates are within $\beta+\eta$ of the true nominal means with probability at least $1-e$. Decide by the closer of the two compact sets of nominal vectors in the supremum norm. On success the other class is at distance at least $\beta+3\eta$. Every selected time is finite.

For the upper estimate on $D$, take $L_0=1/8$ and a random $Z$ with density $1/[z\log(L_0/\delta)]$ on $[\delta,L_0]$. The symmetric lifts of $r-Z$ and $r+Z$ are admissible, and the gap at phase zero is
\[
 \frac{2\sin(tr)}{\log(L_0/\delta)}
       \int_\delta^{L_0}\frac{\sin(tz)}z\dd z .
\]
For any $0\le a_0\le b_0$, we have $|\int_{a_0}^{b_0}(\sin u)/u\dd u|\le3$. The part below one costs at most one. Integration by parts on $[a,b]$ for $a\ge1$ bounds the remaining integral in magnitude by $2/a$. Other phases only decrease the magnitude. This gives the upper bound in \eqref{logscale}.

For the lower estimate let $n=\lceil64/\delta\rceil$, $v_0=r-\delta/2$. Convolve the periodic indicator of $[-v_0,v_0]$ with the probability density $nJ_n(v)/(2\pi)$ on $[-\pi,\pi]$. Its mass outside $|v|<\delta/2$ is at most $2\pi/(n\delta)<1/8$ by $\sin(|v|/2)\ge |v|/\pi$. The convolution lies in $[0,1]$, is at least $7/8$ on the low interval and at most $1/8$ on the high set. Its expectation gap is at least $7(1-\tau)/8-1/8\ge5/16$. The nonconstant cosine coefficients are $2\sin(jv_0)(1-j/n)/(\pi j)$ for $1\le j<n$. Their absolute sum is at most $1+\log n$, giving $D(1+\log n)\ge5/16$.
\end{proof}
\newpage
\subsection{A lower bound as the boundary is approached}
\begin{proposition}\label{div}
For $\beta<D/2$ and any $\alpha>0$,
\begin{equation}\label{boundary}
 B_e(\beta)\ \ge\ \chi_e\,\frac{D(4-D)}{(D-2\beta)^2}.
\end{equation}
\end{proposition}
\begin{proof}
At each action of a pair attaining \eqref{d}, apply \eqref{mask} directly at that phase. Let $d$ be its absolute nominal gap. For $d\le2\beta$ the loss vanishes. Otherwise the midpoint satisfies $|m|\le1-d/2$. By \eqref{binary} and $P(t)\ge1$ the loss per price is at most
\[
 \frac{(d-2\beta)^2}{d(4-d)}
 =\left(1-\frac{2\beta}{d}\right)^2\frac{d}{4-d}
 \le \frac{(D-2\beta)^2}{D(4-D)} .
\]
The two factors are increasing on $2\beta<d\le D\le2$. Apply Lemma~\ref{aff}.
\end{proof}

\section{Interpretation and limitations}\label{limits}
The comparison of the two geometries separates three effects. First, the ideal costs can differ greatly when $\dlt/h_0$ is large. Second, in the interval from $b_-$ to $b_+$ the lower-side cost increases while the upper-side cost retains its order. Third, at sufficiently large bias within \eqref{order} both budgets depend on the same scale. For example, at the center and up to $\beta=\tau$,
\[
 \frac{B_e(\beta)}{B_e(0)}\asymp
 \max\left(1,\frac{\beta}{\delta h_0}\right)^{ap}.
\]
At the center the additional power changes from $ap$ to $p$ once the bias passes $\tau$. These powers describe uniform comparisons up to constants. They need not describe a local derivative of the true optimal budget.

The sufficient range $\beta\le\bb$ and the feasibility boundary $D/2$ both scale as the inverse logarithm of the gap, but the constants matter for feasibility. Theorem~\ref{main} leaves a range below $D/2$ where it supplies no explicit cost law. Proposition~\ref{div} is one-sided. Appendix~\ref{variational} gives a cost characterization in that range and a way to approximate its value by finite convex programs. In particular, Appendices~\ref{variational} and~\ref{grid} show that phase-zero actions suffice for the variational design and that the grid error can be controlled uniformly in the largest time retained. Section~\ref{finite} gives an explicit rule. Appendix~\ref{sep} quantifies the price of restricting the same example to a single time, including a strict improvement by a two-stage test.

The masking argument expressly uses law-dependent perturbations. A calibrated offset common to both hypotheses would change the family of hard experiments. The analysis also leaves open optimal leading constants, uniform constants as $\alpha\downarrow2$, and explicit counterparts of \eqref{order} for $\alpha>6$. The assigned price omits state preparation, classical processing and implementation error outside \eqref{model}. A prediction for a particular device would require separate evidence for these assumptions.

\newpage
\appendix
\section{A variational formula for the feasible range}\label{variational}
For a nominal mean $u$ set $I_\beta(u)=[u-\beta,u+\beta]\cap[-1,1]$. Write $\ell_\beta(u,v)$ for the minimum binary loss over actual means in $I_\beta(u),I_\beta(v)$. For a pair of laws define
\begin{equation}\label{I}
 L_{t,\phi}(\mu,\nu)=\ell_\beta(m_\mu(t,\phi),m_\nu(t,\phi)),\qquad
 \loss=\min_{\mu\in\A,\,\nu\in\B}\sup_{t,\phi}\frac{L_{t,\phi}(\mu,\nu)}{P(t)} .
\end{equation}
The square-root probability vector traces a quarter circle with angle monotone in the mean. Overlapping intervals permit a common mean and disjoint intervals are closest at adjacent endpoints. Thus \eqref{mask} applied at the action itself attains the minimum. This also proves continuity. The function $\ell_\beta$ is jointly convex since the geometric mean is concave and mixtures of feasible actual means are feasible for mixtures of nominal means. Compactness gives a minimizing pair in \eqref{I}, and $\loss=0$ exactly when $\beta\ge D/2$.

\begin{theorem}[Price and affinity]\label{var}
For $\alpha>0$ and $\loss>0$,
\begin{equation}\label{varprice}
 \frac{\chi_e}{\loss}\ \le\ E_e(\beta)\ \le\ B_e(\beta)\ \le\ \frac{\log(1/e)+1}{\loss}.
\end{equation}
It suffices to use phase zero in \eqref{I} and for the upper bound.
\end{theorem}
\begin{proof}
Symmetrizing any two laws preserves their membership and phase-zero means. At phase $\phi$ their means then scale by $\cos\phi$. Apply the common sign flip with this multiplier to optimizing actual signs at phase zero. They remain feasible and the loss cannot increase. Thus restricting to phase zero can only decrease the objective for each pair, and symmetrizing a minimizer of that restricted problem gives the reverse inequality for the minimax values. The lower bound follows from Lemma~\ref{aff} on a minimizing pair with its measurable minimizing responses.

Fix $0<\gamma<\eta<\loss$. By compactness take a finite subcover of the product of classes by strict inequalities $L_i/P_i>\eta$, with $i$ indexing phase-zero actions. Every selected price satisfies $P_i<1/\eta$ since $L_i\le1$. The image of the cross-pairs under $(L_i/P_i)_i$ plus the nonnegative orthant is closed by compactness and convex by joint convexity. Project the excluded vector $\eta\mathbf 1$ onto this upper set. The displacement from the vector to its projection is a nonzero separating normal with nonnegative entries. Normalizing to weights $\lambda_i$ of sum one gives $\sum_i\lambda_i L_i/P_i\ge\eta$ for every pair.

Discard zero weights and put $s_0=\sum_i\lambda_i/P_i$, $\pi_i=\lambda_i/(P_i s_0)$. Under this reference index law the sets of joint distributions of index and sign are compact convex images of the laws and their allowed mean vectors. Every cross-pair has loss at least $\sum_i\pi_i L_i\ge\eta/s_0$. Privately replace each sign by a fair sign with a sufficiently small positive probability. Uniform continuity on this finite simplex ensures loss at least $\gamma/s_0$ and every coordinate is positive.

Choose a smoothed pair $P_*,Q_*$ maximizing affinity $A_*$. As in \cite{gjn}, differentiate along a segment in each set starting at the maximizer. For $f=\sqrt{Q_*/P_*}$ the two derivatives give
\[
 \E_P f\le A_*\le1-\gamma/s_0,\qquad \E_Q f^{-1}\le A_* .
\]
These bounds hold for every respective smoothed joint law with reference probabilities $\pi$.

\newpage
Keep the scores but actually draw each fresh index with probabilities
\begin{equation}\label{tilt}
 \widehat\pi_i=\pi_i e^{-\gamma P_i}/Z,\qquad
 Z=\sum_i\pi_i e^{-\gamma P_i}\ge1-\gamma/s_0.
\end{equation}
At any history, collect the current conditional sign laws for each possible index. With that fixed vector the reference joint law belongs to the indicated convex set, even if the response rule was chosen knowing the design. Thus under the first class, for $Y$ now denoting the smoothed sign,
\[
 \E_{\widehat\pi}[e^{\gamma P_i} f(i,Y)\mid\mathcal F]
 =Z^{-1}\sum_i\pi_i\E[f(i,Y)\mid\mathcal F,i]\le A_*/Z\le1.
\]
Under the second class the same holds with $f^{-1}$. The products of these price-weighted scores are nonnegative supermartingales. This argument uses fresh draws and no anticipation. Conditional selection in convex tests is also treated in \cite{bhlp,jn}.

Stop when cumulative price first reaches $\log(1/e)/\gamma$. The number of draws is bounded because each costs at least one. Choose the second class when the product of the unweighted $f$ scores is at least one. On either error the relevant stopped supermartingale is at least $1/e$. Bounded stopping and Markov's inequality give both error bounds. Overshoot is less than $1/\eta$. Let $\gamma,\eta$ increase to $\loss$ in the infimum. The lower bound here alone does not give the logarithmic dependence on risk in Theorem~\ref{main}.
\end{proof}

\section{A finite grid with a price-dependent error bound}\label{grid}
The square root of \eqref{I} admits a particularly simple discretization. By the symmetry argument in Theorem~\ref{var} we may work with magnitudes $x\in[0,1]$ and times $t\in[0,U]$, $U\ge1$, at phase zero. Include $0,r-\delta,r,1$ in a spectral grid of maximum spacing $\xi$. Include $0,1,U$ in a time grid of maximum spacing $\eta\le1$. Let $I_g$ denote the minimum of the largest grid loss divided by the corresponding price, using arbitrary probability weights on the spectral grid subject to the exact class constraints. This is a finite convex program.

\begin{proposition}[Linear error for the square root]\label{mesh}
For $\alpha\ge2$, set $C_\alpha=\alpha(\alpha-1)2^{\alpha-2}/8$. Then
\begin{equation}\label{gridbound}
 \left(\sqrt{I_g}-\xi/2\right)_+
 \ \le\ \sqrt{\loss}\ \le\
 \max\left\{\sqrt{1+C_\alpha\eta^2}\sqrt{I_g}+\eta/2,\ U^{-\alpha/2}\right\}.
\end{equation}
In particular the errors from the two grid spacings have coefficients independent of $U$.
\end{proposition}
\begin{proof}
Moving each nominal mean by at most $b_0$ moves either allowed interval by Hausdorff distance at most $b_0$. For two actual means within $b_0$, their square-root probability vectors are at distance at most $\sqrt{b_0}$ since $(\sqrt x-\sqrt y)^2\le|x-y|$. The square root of the minimum loss is $1/\sqrt2$ times the minimum distance of the corresponding vector sets. Applying the triangle inequality in both directions therefore gives
\begin{equation}\label{modulus}
 \left|\sqrt{\ell_\beta(u,v)}-\sqrt{\ell_\beta(u',v')}\right|
 \le\sqrt{2b_0}
 \quad\text{if}\quad \max(|u-u'|,|v-v'|)\le b_0 .
\end{equation}
\newpage
Replace each spectral point of a minimizing pair by a mixture of its adjacent grid points with the original point as mean. Keep grid points fixed. The included endpoints ensure that no required low or high mass leaves its allowed interval. Linear interpolation of $\cos(tx)$ in $x$ has error at most $t^2\xi^2/8$ by its second derivative. After integration this bounds each change of nominal mean. By \eqref{modulus} the change in the square root of priced loss is at most $t\xi/(2\sqrt{P(t)})\le\xi/2$. Restriction to grid times and minimization prove the left inequality of \eqref{gridbound}.

For the right inequality take a grid minimizer. At a time between consecutive nodes $t_i,t_{i+1}$ interpolate their two nominal means linearly with weights $\omega_i,\omega_{i+1}$. The error in either mean is at most $\eta^2/8$, since $x^2\le1$. Convexity bounds the loss of the interpolated means by $I_g\sum_j\omega_jP(t_j)$ with the sum over these two nodes. Below time one this price average is one. Above one, linear interpolation of $t^\alpha$ gives
\[
 0\le\sum_j\omega_jP(t_j)-P(t)
   \le \alpha(\alpha-1)(t+\eta)^{\alpha-2}\eta^2/8
   \le C_\alpha\eta^2 P(t).
\]
There is no cell straddling the change of price at one. Apply \eqref{modulus} and divide by $\sqrt{P(t)}$. The tail $t>U$ contributes at most $U^{-\alpha/2}$ in square-root units. Taking the supremum proves \eqref{gridbound}.
\end{proof}

\paragraph{Computing a certified interval.}
A formulation using second-order cones is immediate. At each grid time introduce two actual means in their allowed intervals, and write $p_\sigma,q_\sigma$ for the resulting probabilities of $\sigma=\pm1$. Use nonnegative variables $u_\sigma$ with
\[
 u_\sigma^2\le p_\sigma q_\sigma,\qquad
 1-u_+-u_-\le \lambda P(t).
\]
Minimizing the common $\lambda\ge0$ over these constraints and the spectral weights gives $I_g$, since each $u_\sigma$ can be increased to the geometric mean. If rigorous bounds $0\le I_g^-\le I_g\le I_g^+$ are available, substitute $I_g^-$ on the left of \eqref{gridbound} and $I_g^+$ on the right. Squaring and applying \eqref{varprice} reverses the roles of upper and lower bounds for the price. A zero lower bound for $\loss$ gives no finite upper price by this procedure.

\paragraph{Choice of resolution.}
For example, to control additive error in $\sqrt{\loss}$ at scale $\epsilon\in(0,1)$, one can take $\xi,\eta\le\epsilon$ and $U\ge\epsilon^{-2/\alpha}$. Since $I_g\le1$, the multiplicative price term contributes at most $C_\alpha\epsilon^2/2$ to the additive error. This estimate makes no claim about the accuracy of a floating-point solver. In particular, an additive guarantee on $\sqrt{\loss}$ need not resolve the relative cost very close to infeasibility.
\newpage

\subsection{A sharper bound when the bias is positive}
\begin{corollary}[Interpolation away from the endpoints]\label{quad}
For $0<\beta<1$ let $d_\beta=\sqrt{2\beta(2-\beta)}$ and put $\lambda=\min(1,(\alpha-2)/2)$ for $\alpha\ge2$. In \eqref{gridbound} one may replace $\xi/2$ and $\eta/2$, respectively, by
\begin{equation}\label{positive}
 e_x=\min\left\{\frac{\xi}2,
  \left(\frac{\xi}2\right)^{1-\lambda}
  \left(\frac{\xi^2}{8d_\beta}\right)^\lambda\right\},
 \qquad
 e_t=\min\left\{\frac{\eta}2,\frac{\eta^2}{8d_\beta}\right\}.
\end{equation}
For fixed positive bias this gives a spectral error of order at most $\xi^{\min(2,\alpha/2)}$ and a time error of order at most $\eta^2$, uniformly in $U$.
\end{corollary}
\begin{proof}
Where $|u-v|>2\beta$, both minimizing actual means lie in $[-1+\beta,1-\beta]$. The square-root probability vector $f(y)=(\sqrt{(1+y)/2},\sqrt{(1-y)/2})$ has derivative of norm $1/(2\sqrt{1-y^2})$. Thus $\sqrt{\ell_\beta}$ is Lipschitz in the supremum norm of the two nominal means with constant $1/d_\beta$. Indeed each of the two endpoints moves at unit speed at most for a unit-speed segment in this norm. The distance of their images is divided by $\sqrt2$. On the strip $|u-v|\le2\beta$ the loss vanishes. Split a segment at the boundaries of the strip and use continuity to obtain the same global bound.

In the proof of Proposition~\ref{mesh} we may therefore use $b_0/d_\beta$ alongside $\sqrt{2b_0}$ in \eqref{modulus}. Time interpolation immediately yields $e_t$. For spectral interpolation, the unpriced bound is the minimum of $t\xi/2$ and $t^2\xi^2/(8d_\beta)$. It is bounded by their weighted geometric mean with exponents $1-\lambda,\lambda$ for $t>0$. Division by $\sqrt{P(t)}$ removes $t^{1+\lambda}$ because $1+\lambda\le\alpha/2$. At time zero the interpolation error is zero.
\end{proof}

\paragraph{Why the improvement depends on bias.}
The derivative of $f$ becomes unbounded at either deterministic sign. An active pair under the minimizing perturbation stays a distance of at least $\beta$ from those endpoints. The regularity belongs to the minimized loss. It imposes no smoothness assumption on the actual causal kernels. The improvement is nonuniform as $\beta\downarrow0$, which is why \eqref{positive} retains the linear bound as well.

\subsection{A finite example with a continuous guarantee}\label{enclosure}
To illustrate the bound away from the asymptotic assumptions, choose
\[
 r=1/3,\qquad\delta=1/6,\qquad \tau=1/100,\qquad
 \beta=1/128,\qquad\alpha=4 .
\]
Use times $i/4096$ from $0$ to $8$ inclusive. On the magnitude axis take the admissible laws $0.99D_{1/6}+0.01D_1$ and $D_{1/3}$. They lie on every spectral grid containing the required endpoints. Their nominal means at phase zero are
\[
 A(t)=0.99\cos(t/6)+0.01\cos t,\qquad B(t)=\cos(t/3).
\]
\newpage
\paragraph{A certificate at one time.}
The largest priced loss for this pair over the time grid occurs at $t_*=4727/4096$, with $A(t_*)-B(t_*)>2\beta$. Since $t_*<\pi$, the cosine is decreasing in magnitude on the whole support. Every low-class law has mean at least $A(t_*)$ and every high-class law has mean at most $B(t_*)$. Moving the higher mean up or the lower one down cannot decrease the minimum loss, by the quarter-circle description. The grid maximum for this pair is therefore a lower bound even with continuous spectra. Feasibility makes it an upper bound on $I_g$ as well. This proves equality on the grid, without a numerical optimization tolerance.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Lower endpoint & Upper endpoint\\
\midrule
$\sqrt{I_g}$ & $0.029078818255494$ & $0.029078818255495$\\
$\sqrt{\loss}$ using \eqref{gridbound} & $0.0290788182$ & $0.0292008938$\\
$\sqrt{\loss}$ using \eqref{positive} & $0.0290788182$ & $0.0290788657$\\
\bottomrule
\end{tabular}
\end{center}

\noindent
The lower endpoint in both continuous rows uses the single-time certificate directly. For their upper endpoints use $C_4=6$, $\eta=1/4096$, and $U^{-\alpha/2}=1/64$. The second continuous enclosure is over $2500$ times narrower for this grid. This comparison is between two guaranteed interval widths for the square root of the information quantity. It does not give a corresponding factor for the observation price.

\paragraph{Verification of the grid maximum.}
For ordered actual means $u\ge v$ after masking, compute
\[
 \HH=1-\tfrac12\big[\sqrt{(1+u)(1+v)}+\sqrt{(1-u)(1-v)}\big].
\]
A bound valid for every grid time follows by taking the outermost nominal endpoints before masking. For the lower check at $t_*$ take the inner endpoints. The largest upper bound on the square root of priced loss at all other nodes is below $0.029078818220$. This separates the winning node strictly.

The accompanying integer calculation encloses each cosine through Taylor degree $65$ (last nonzero degree $64$), with remainder at most $|x|^{66}/66!$. It rounds each operation on the terms outward on a lattice of spacing $2^{-160}$, uses integer square roots and compares prices as rationals. A second calculation uses the complex rotation of angle $1/(6\cdot4096)$, component rounding at scale $10^{48}$, and the identity
\[
 (1-\HH)^2=\tfrac12\big(1+uv+\sqrt{(1-u^2)(1-v^2)}\big).
\]
The step multiplier has Euclidean error at most $3\cdot10^{-48}$ by Taylor bounds. With computed norm at most two, checked at each step, multiplication and rounding add less than $8\cdot10^{-48}$ to the Euclidean error per step relative to an exact rotation. Both calculations verify the same maximizing index and the displayed grid interval over all $32769$ times. Interpolation and the omitted-time bound give the continuous upper endpoint.
\newpage
\subsection{A fixed-risk test for the same example}\label{finite}
A near-maximizer of the priced loss suggests a single observation time here. For a finite error target the integer threshold on a count also matters. The time for the test below differs slightly from $t_*$ in Section~\ref{enclosure}.

\begin{proposition}[Concrete price bounds]\label{finiterisk}
For the parameters of Section~\ref{enclosure} and $e=1/10$, the pathwise budget satisfies
\begin{equation}\label{concrete}
 \boxed{\qquad 473<B_{1/10}(1/128)<963.\qquad}
\end{equation}
The upper bound is achieved by the following rule. Take $541$ phase-zero observations at $t_0=4731/4096$. Declare $\B$ if at least $13$ signs are negative and $\A$ otherwise.
\end{proposition}
\begin{proof}
For the lower bound, $\chi_{1/10}=2/5$. Section~\ref{enclosure} and Theorem~\ref{var} give
\[
 B_{1/10}(1/128)\ge\frac{2/5}{\loss}
 \ge\frac{2/5}{(0.0290788657)^2}>473 .
\]
For the proposed test, at every history the conditional probability of a negative sign is bounded above under $\A$ and below under $\B$ by
\[
 \begin{aligned}
  \Pr_{\A}(Y=-1\mid\mathcal F,t_0,0)
    &\le (1-A(t_0)+\beta)/2 \le p_A=0.016031,\\
  \Pr_{\B}(Y=-1\mid\mathcal F,t_0,0)
    &\ge (1-B(t_0)-\beta)/2 \ge p_B=0.032696 .
 \end{aligned}
\]
The inequalities hold for every law and kernel in the indicated class. As $t_0<\pi$, monotonicity in magnitude again gives the two extremal nominal means. The last inequalities follow from alternating cosine sums through degrees $16$ and $18$ at $t_0/6,t_0,t_0/3$.

Generate each negative-sign indicator by comparing an independent uniform draw to its conditional probability. Using the same uniform draws with threshold $p_A$ dominates the count under $\A$ path by path. With threshold $p_B$ it bounds the count below under $\B$. This coupling uses the conditional laws and allows the errors in the means to depend on all past signs. Write
\[
 C(p)=\sum_{j=0}^{12}\binom{541}{j}p^j(1-p)^{541-j}.
\]
The two error probabilities are bounded, respectively, by
\[
 1-C(p_A)<0.099987,\qquad C(p_B)<0.099916 .
\]
These are rational inequalities, obtained by clearing the denominator $10^{6\cdot541}$ in the sums. Finally, the total price is $541(4731/4096)^4<963$.
\end{proof}

\noindent
The lower bound holds for all adaptive policies. Appendix~\ref{sep} sharpens both ends of this interval and determines the optimum for one deterministic time. Here $R=3/50$, so the example illustrates the general testing and approximation results independently of the limit $R\to\infty$.
\newpage
\section{A finite separation between time schedules}\label{sep}
Retain $r=1/3$, $\delta=1/6$, $\tau=1/100$, $\beta=1/128$, $\alpha=4$ and $e=1/10$. Write $B=B_e(\beta)$ for the unrestricted pathwise price. Write $B^{(1)}$ for its counterpart when \emph{one deterministic time} must be chosen in advance and used on every shot. Arbitrary phases, private randomness, adaptation of phases and stopping remain allowed. Neither randomization over times nor a predetermined list with different times belongs to this restricted class.

\begin{theorem}[Finite comparison]\label{finitecomparison}
For this instance we obtain the strict bounds
\begin{equation}\label{separation}
 \boxed{\quad 603.6<B<962.31<962.4645<B^{(1)}<962.4646 .\quad}
\end{equation}
In fact $B^{(1)}=541 t_\circ^4$ for the unique root specified in Section~\ref{root}. A deterministic two-stage rule suffices for the upper bound on $B$.
\end{theorem}
The price reduction certified here is small. The result does not compare adaptive policies with the class of all predetermined lists. Throughout this appendix the argument concerns the maximum price along any execution path.

\subsection{Improving the lower bound for unrestricted time choice}
Use the symmetric lifts of the pair in Section~\ref{enclosure} with the phase-zero mask and common phase channel of Section~\ref{lower}. Let
\[
 h(t)=\ell_\beta(A(t),B(t)),\qquad
 J=\sup_{t\ge0}\frac{-\log(1-h(t))}{P(t)}.
\]
Here $B(t)$ is the nominal mean from Section~\ref{enclosure}. At any phase the conditional affinity for these fixed kernels is at least $\exp(-J P(t))$. For a remaining pathwise price $b$, induction on $\lfloor b\rfloor$ gives future transcript affinity at least $\exp(-Jb)$. The claim holds at a stop. At the next action sum the child affinities with the square-root branch weights. Every child contributes a factor at least $\exp(-J(b-P(t)))$ and the sum of the weights is at least $\exp(-JP(t))$. Integrating over the random seed preserves the bound. Decision affinity is at most $2\sqrt{e(1-e)}=3/5$. Thus
\begin{equation}\label{loglower}
 B\ge\log(5/3)/J .
\end{equation}

At the $32769$ nodes $t_i=i/4096$ up to $8$, the integer bounds of Section~\ref{enclosure} give
\begin{equation}\label{gridlog}
 \max_i \frac{h(t_i)(2-h(t_i))}{2(1-h(t_i))P(t_i)} < (0.029090)^2 .
\end{equation}
Each comparison uses the upper bound on $h(t_i)$, followed by rational operations. The numerator divided by $2(1-h)$ bounds $-\log(1-h)$ from above by the trapezoid inequality for $\int_0^h(1-u)^{-1}\dd u$. The maximum of this upper estimate need not occur at the maximizer of $h/P$.

\newpage
For the continuous extension, put $d=\sqrt{\beta(2-\beta)}$. Every active masked pair has means in $[-1+\beta,1-\beta]$ and hence affinity at least $d$, by evaluating the two extreme endpoints. Inactive pairs have affinity one. The function $-\log(1-\ell_\beta)$ is convex by increasing convex composition. The square root of this function is Lipschitz in the two nominal means with supremum-norm constant at most $1/(\sqrt2\,d^2)<46$. Indeed Corollary~\ref{quad} supplies $1/(\sqrt2\,d)$ for $\sqrt{\ell_\beta}$, and for $0<y\le\sqrt{1-d}$,
\[
 \frac{\dd}{\dd y}\sqrt{-\log(1-y^2)}
 =\frac{y}{(1-y^2)\sqrt{-\log(1-y^2)}}\le 1/d .
\]
Use continuity at zero. Apply the time interpolation proof of Proposition~\ref{mesh} to this fixed pair with $\eta=1/4096$. Since $d>1/9$ and $\log9<3$ the omitted times contribute at most $3/8^4$ to $J$. Thus
\[
 \sqrt J\le\max\left\{\sqrt{1+6\eta^2}\,(0.029090)+46\eta^2/8,\,
                 \sqrt3/64\right\}<0.029091 .
\]
In \eqref{loglower} use $\log(5/3)>0.51082$, for example by the first six terms of the positive series for $2\operatorname{arctanh}(1/4)$. This proves $B>603.6$.

\subsection{A two-stage rule with no private randomization}\label{adaptive}
Use phase zero throughout. Let $K$ be the number of negative signs among the first $390$ measurements at time $1.156$. Apply the following rule, where the final count includes both stages.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
First count & Additional shots & Second time & Decide $\B$ at total count\\
\midrule
$K\le6$ & $103$ & $1.2675$ & $\ge12$\\
$K\ge7$ & $151$ & $1.1519$ & $\ge13$\\
\bottomrule
\end{tabular}
\end{center}
Decide $\A$ otherwise. The maximum of $390(1.156)^4+103(1.2675)^4$ and $390(1.156)^4+151(1.1519)^4$ is less than $962.31$. These constants were selected by a numerical search. We verify feasibility directly.

At $t<\pi$ the extremal bounds on the conditional negative-sign probabilities under $\A,\B$ are respectively an upper bound $a(t)$ and a lower bound $b(t)$, where
\begin{equation}\label{ab}
 a(t)=\tfrac12(1-A(t)+\beta),\qquad b(t)=\tfrac12(1-B(t)-\beta).
\end{equation}
For the three times in the order first stage, low-count branch, high-count branch, outward rounding gives the following usable bounds in units of $10^{-15}$.
\[
 \begin{array}{c|rr}
 t & a(t)\text{ rounded up} & b(t)\text{ rounded down}\\\hline
 1.156  &16050157702540&32757152596107\\
 1.2675 &18416971480332&40060406579958\\
 1.1519 &15966759498253&32500742214290
 \end{array}
\]
All three arguments of each cosine series are below $\sqrt2$. Alternating sums through degrees 22 and 24 suffice for these bounds.
\newpage

Write $F_{n,p}(m)=\Pr(\operatorname{Bin}(n,p)\le m)$ and $M_{n,p}(m)$ for the corresponding mass at $m$. Use $F_{n,p}(m)=0$ for $m<0$. Index the three rows by $0,1,2$ and denote the actual rounded probability bounds by $a_i,b_i$. Given $K=j$, use the row $i=1$ or $2$ with second count $n_i$ and total threshold $k_i$. By the uniform coupling argument of Section~\ref{finite}, the conditional error ceilings are
\[
 U_j=1-F_{n_i,a_i}(k_i-j-1),\qquad
 V_j=F_{n_i,b_i}(k_i-j-1).
\]
Each is monotone within a branch. The jump between branches must be checked separately, since both the price and the threshold change. Integer sums give
\[
 U_6<0.01226<0.03507<U_7,\qquad
 V_6>0.76803>0.63246>V_7 .
\]
Therefore $U_j$ increases and $V_j$ decreases in the weak sense on the full range. Coupling the first stage now gives total errors at most
\begin{equation}\label{risks}
 \sum_{j=0}^{390}M_{390,a_0}(j)U_j<0.099990,\qquad
 \sum_{j=0}^{390}M_{390,b_0}(j)V_j<0.099997 .
\end{equation}
Only terms through $12$ need explicit evaluation, since $(U_j,V_j)=(1,0)$ thereafter. The conditional ceilings hold after every history and the two sums are rational. This finishes the constructive bound in \eqref{separation}.

\subsection{A lower bound for every single-time policy}\label{single}
The remaining comparison ranges over a continuum of times. We use the same symmetric pair with negative-sign probabilities in \eqref{ab} whenever $a(t)<b(t)$. For $0\le t\le6$ the nominal order $A(t)\ge B(t)$ follows from
\[
 1-A(t)\le(3/160)t^2,\qquad 1-B(t)\ge 2t^2/(9\pi^2).
\]
Here $1-\cos x\le x^2/2$ and $1-\cos x\ge2x^2/\pi^2$ on $[0,\pi]$. The upper bound $1-\cos x\le x^2/2$ also holds for all real $x$. When $a(t)\ge b(t)$ midpoint masking gives identical kernels. Otherwise the fixed pair allows the ordered probabilities $a(t)<b(t)$ at phase zero. Generate the response at any requested phase by a common random flip with mean multiplier $\cos\phi$.

A policy at a deterministic time $t$ with budget $C$ has at most $\lfloor C/P(t)\rfloor$ shots. Its entire stopped experiment on these kernels can be simulated from that many independent phase-zero signs by generating the flips as requested and discarding unused observations. This includes adaptive phases and a randomized terminal decision. Thus a lower bound against the more informative sign experiment rules out \emph{all} such policies. For $t>\!6$ and the prices considered here not even one shot is affordable.

\paragraph{Interval version.}
Both $a,b$ are increasing on $[0,6]$. For $a$ use $\sin(t/6)\ge t/(3\pi)$ and $\sin t\ge-t$. For $b$ use $\sin(t/3)>0$ off zero. In a cell $[l,h]$ use
\[
 n=\lfloor C/P(l)\rfloor,\qquad p\le a(l),\qquad q\ge b(h).
\]
\newpage
If $n=0$ or $p\ge q$ no test succeeds. Otherwise the Bernoulli experiment at probabilities $p,q$ can simulate every active pair $a,b$ in the cell. In fact the affine map
\[
 x\mapsto a+\frac{b-a}{q-p}(x-p)
\]
takes $[0,1]$ into $[0,1]$ because $p\le a<b\le q$, and is implemented by a common random channel on each sign. Extra shots can be ignored.

For $0<p<q<1$, let $m$ be any count and put $w=M_{n,q}(m)/M_{n,p}(m)$. The smallest possible weighted sum of errors, with weights $w,1$, is the sum of the smaller weighted probabilities at each count. The likelihood ratio increases with count, so this sum is
\[
 F_{n,q}(m)+w\big(1-F_{n,p}(m)\big).
\]
If the sum exceeds $(1+w)/10$, both errors cannot be at most $1/10$. The equivalent integer check after clearing denominators is
\begin{equation}\label{exclude}
 (10F_{n,q}(m)-1)M_{n,p}(m)>
 (10F_{n,p}(m)-9)M_{n,q}(m).
\end{equation}
This test of impossibility includes all randomized decisions. It is the elementary likelihood-ratio argument for the Bernoulli pair.

\paragraph{Exterior coverage.}
Set $C=962.46453$ and $[l_0,h_0']=[1.15490,1.15491]$. The two intervals $[0,l_0]$ and $[h_0',6]$ are covered by 185 closed cells. The following procedure specifies the certificate and how to check it.
\begin{enumerate}
\item Represent time endpoints in units of $10^{-14}$. On each cell use the count bound above, round $a(l)$ down and $b(h)$ up in units of $10^{-15}$, and take the first $m$ with $10F_{n,p}(m)\ge9$. Use the trivial exclusions first.
\item Enclose each cosine by its Taylor polynomial through degree 55 and remainder $|x|^{56}/56!$, rounding the term recurrence outwards in units of $10^{-40}$. For a sign-safe lower bound on $a$ take upper cosine estimates and for the upper bound on $b$ take a lower cosine estimate.
\item If \eqref{exclude} is inconclusive, split at the integer midpoint rounded down and test both closed children. Every leaf passes with maximum depth 17. The file \texttt{anc/cover.json} lists the endpoints and, for each nontrivial cell, the separating count. A second verification uses Taylor degree 49 and a different probability lattice to check the same cover.
\end{enumerate}

Inside the remaining interval $[l_0,h_0']$ at most $541$ shots are affordable since $542l_0^4>C$. Equation~\eqref{exclude} holds on this whole interval for $n=540$ and $m=12$, using $p$ rounded below $a(l_0)$ and $q$ above $b(h_0')$. Thus any successful policy of cost at most $C$ must be able to take $541$ shots there.

\newpage
\subsection{The exact common-time optimum}\label{root}
In this interval abbreviate $F_x=F_{541,x}(12)$, $M_x=M_{541,x}(12)$, and set
\begin{equation}\label{ties}
 g_A(t)=\frac{F_{a(t)}-9/10}{M_{a(t)}},\qquad
 g_B(t)=\frac{F_{b(t)}-1/10}{M_{b(t)}}.
\end{equation}
For the rule declaring $\B$ above count 12, $\A$ below 12 and $\B$ with probability $r_0$ at 12, both error bounds hold exactly when $g_B(t)\le r_0\le g_A(t)$ for the extremal pair. If $g_A<g_B$, \eqref{exclude} at $m=12$ rules out every test. Conversely, here $t<\pi$ so \eqref{ab} bounds the probabilities for all laws and every history. The randomized threshold is monotone in the count. Hence the same inequalities suffice for the full model by coupling.

The two functions lie in $(0,0.01)$ on the entire residual interval. To see this, the endpoint bounds give $0.016<a(t)<0.017$ and $0.032<b(t)<0.033$. For either probability in a bracket $[p,q]$, use $F_q\le F_x\le F_p$ and
\[
 \binom{541}{12}p^{12}(1-q)^{529}\le M_x\le
 \binom{541}{12}q^{12}(1-p)^{529}.
\]
With the actual outward-rounded endpoints of $a$ and $b$ at $l_0,h_0'$, these bounds give $0.00184<g_A<0.00196$ and $0.00176<g_B<0.00211$.

For $g=(F_x-c)/M_x$, direct differentiation yields
\[
 \frac{\dd g}{\dd x}=-\frac{529}{1-x}-g\,\frac{12-541x}{x(1-x)} .
\]
The second term has magnitude below $4$ and the derivative lies between $-554$ and $-525$. Also $0<a'(t)<0.022$ and $b'(t)>0.04$ by the elementary sine bounds above. Therefore
\[
 (g_A-g_B)'(t)>525(0.04)-554(0.022)>0 .
\]
Using the same outward enclosures at each of two rational times gives
\[
 (g_A-g_B)(1.15490660410)<-1.5\cdot10^{-10},\qquad
 (g_A-g_B)(1.15490660412)>3.0\cdot10^{-10}.
\]
There is exactly one root $t_\circ$ in this window. At the root the common value of the tie probabilities in \eqref{ties} is in $(0,1)$, so the rule is feasible. Every smaller time in the residual interval fails even with 541 shots, and every larger one requires at least 541 shots at a higher price. The exterior coverage applies since $541t_\circ^4<C$. Consequently
\[
 962.46450990<B^{(1)}=541t_\circ^4<962.46450998 .
\]
This completes Theorem~\ref{finitecomparison}. All real intervals in the exclusion are closed. The checks do not extrapolate from sampled times. The second implementation recomputes cell probabilities and binomial sums using the stored endpoints and cuts, and verifies the root signs and the two-stage error bounds by separate arithmetic.

{\small\noindent\textbf{Computational checks.}
From the source directory, run \texttt{python3 -IB anc/verify.py} with Python 3.12. The scripts use only the standard library. They check the finite calculations in Appendices~\ref{grid} and~\ref{sep}. The arguments extending these calculations to all times and histories are given in the text.\par
\smallskip\noindent\textbf{Use of AI.}
ChatGPT was used extensively for mathematical derivations, proof development, drafting, revision and the Python checks. The manuscript is primarily AI-generated. The checks do not provide independent peer review or formal verification.\par}

\newpage


\begin{thebibliography}{16}
\small\setlength{\itemsep}{3pt}
\bibitem{p1} A. Sadahiro.
\emph{Sharp Resource Bounds for Single- and Multi-Action Spectral-Mass Certification}.
Hexagon 2612.01533v1 (2026).
\url{https://hexagonmath.org/2612.01533v1}.

\bibitem{p2} A. Sadahiro.
\emph{Geometric Resource Transitions in Spectral-Mass Certification with Time-Evolution Measurements}.
Hexagon 2612.01816v1 (2026).
\url{https://hexagonmath.org/2612.01816v1}.

\bibitem{p3} A. Sadahiro.
\emph{Sharp Critical Resource Laws for Spectral Certification at a Geometric Transition}.
Hexagon 2612.02057v1 (2026).
\url{https://hexagonmath.org/2612.02057v1}.

\bibitem{lt} L. Lin and Y. Tong.
Heisenberg-limited ground-state energy estimation for early fault-tolerant quantum computers.
\emph{PRX Quantum} \textbf{3}, 010318 (2022).
\url{https://doi.org/10.1103/PRXQuantum.3.010318}.

\bibitem{kly} S. Kimmel, G. H. Low and T. J. Yoder.
Robust calibration of a universal single-qubit gate-set via robust phase estimation.
arXiv:1502.02677 (2015).
\url{https://arxiv.org/abs/1502.02677}.

\bibitem{lny} H. Li, H. Ni and L. Ying.
On adaptive low-depth quantum algorithms for robust multiple-phase estimation.
arXiv:2303.08099 (2023).
\url{https://arxiv.org/abs/2303.08099}.

\bibitem{ding} Z. Ding, Y. Dong, Y. Tong and L. Lin.
Robust ground-state energy estimation under depolarizing noise.
arXiv:2307.11257 (2023).
\url{https://arxiv.org/abs/2307.11257}.

\bibitem{nv} S. Nitinawarat and V. V. Veeravalli.
Controlled sensing for sequential multihypothesis testing with controlled Markovian observations and non-uniform control cost.
arXiv:1310.1844 (2013).
\url{https://arxiv.org/abs/1310.1844}.

\bibitem{gjn} A. Goldenshluger, A. Juditsky and A. Nemirovski.
Hypothesis testing by convex optimization.
\emph{Electronic Journal of Statistics} \textbf{9}, 1645--1712 (2015).
\url{https://arxiv.org/abs/1311.6765}.

\bibitem{bhlp} F. G. S. L. Brand\~ao, A. W. Harrow, J. R. Lee and Y. Peres.
Adversarial hypothesis testing and a quantum Stein's lemma for restricted measurements.
arXiv:1308.6702 (2013).
\url{https://arxiv.org/abs/1308.6702}.
\bibitem{kkj} R. Kshirsagar, A. Katabarwa and P. D. Johnson. On proving the robustness of algorithms for early fault-tolerant quantum computers. \href{https://arxiv.org/abs/2209.11322}{arXiv 2209.11322}.
\bibitem{wan} K. Wan, M. Berta and E. T. Campbell. A randomized quantum algorithm for statistical phase estimation. \href{https://arxiv.org/abs/2110.12071}{arXiv 2110.12071}.
\bibitem{kcg} E. Kaufmann, O. Capp\'e and A. Garivier. On the complexity of best-arm identification in multi-armed bandit models. \href{https://jmlr.org/papers/v17/kaufman16a.html}{Journal of Machine Learning Research 17 (2016)}.
\bibitem{jn} A. Juditsky and A. Nemirovski. On sequential hypotheses testing via convex optimization. \href{https://arxiv.org/abs/1412.1605}{arXiv 1412.1605}.

\bibitem{nav} S. Nitinawarat, G. K. Atia and V. V. Veeravalli. Controlled sensing for multihypothesis testing. \href{https://arxiv.org/abs/1205.0858}{arXiv 1205.0858}.
\bibitem{vcg} G. Vershinin, A. Cohen and O. Gurewitz. On cost-aware designs for sequential hypothesis testing. \href{https://arxiv.org/abs/2512.19067}{arXiv 2512.19067}.
\end{thebibliography}
\end{document}